\documentclass[11pt,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\newcommand{\C}{\mathbb{C}}

\newcommand{\M}{\mathcal{M}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\X}{\mathcal{X}}
\newcommand{\hX}{\hat X}
\newcommand{\hk}{\hat\kappa}
\newcommand{\hH}{\hat H}
\newcommand{\kp}{\kappa'}
\newcommand{\ve}{\varepsilon}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\br}[2]{\{#1,#2\}}

\DeclareMathOperator*{\Res}{Res}

\title{All meromorphic first integrals of the planar \texorpdfstring{$n$}{n}-pendulum}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
For any positive lengths and masses, the energy generates the meromorphic first integrals of a planar pendulum with $n\ge2$ rods in a nonzero uniform field, even if the integrals are allowed to depend meromorphically on time on an arbitrarily small disc. Without a field every meromorphic first integral is a meromorphic function of the energy and angular momentum. The corresponding assertions hold for entire and rational functions. In gravity every commuting meromorphic symplectic field is a multiple of the motion by a function of energy. We prove a rank test for analytic continuation that allows essential singularities of the integrals in the scaling parameter. For an odd number of rods the decisive term is the pair of second harmonics in the variation of a single pendulum.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth} X r@{}}
\toprule
Setting & Conclusion & Section \\
\midrule
Any $n\ge2$ & A rank test for integrals with explicit time dependence & \ref{s:test}\\
Gravity, $n=2r$ & Only the energy, including the double pendulum & \ref{s:even}\\
Gravity, $n=2r+1$ & Only the energy, including the triple pendulum & \ref{s:odd}\\
Zero gravity & Energy and angular momentum generate the field & \ref{s:free}\\
\bottomrule
\end{tabularx}
\end{center}
\section{The planar pendulum}

Write $z_j=\exp(i\theta_j)$, with angles measured from the downward vertical. The lengths $l_j$ and the masses $m_j$ at the successive ends are positive. Put
\[
 A_{ij}=l_il_j\sum_{b\ge\max(i,j)}m_b,\qquad
 K=\tfrac12\sum A_{ij}\dot z_i(z_j^{-1})^{\displaystyle\cdot},\qquad
 V=-\frac{g}{2l_1}\sum A_{1j}(z_j+z_j^{-1}).
\]
We work on the tangent bundle of the open part of $(\mathbb C^*)^n$ where the kinetic form is nonsingular. The symplectic structure is the one given by its Legendre transform. Write $H=K+V$ and let $\ell$ generate simultaneous rotation.

\begin{maintheorem}\label{m:plane}
For every $n\ge2$, every choice of the masses and lengths and every single-valued meromorphic first integral $F$,
\[
 g>0\ \Longrightarrow\ dF\wedge dH=0,\qquad
 g=0\ \Longrightarrow\ dF\wedge dK\wedge d\ell=0.
\]
In the first case even a meromorphic solution of
$\partial_t F+\{F,H\}=0$ on the product of the phase space with any connected open time domain in $\mathbb C$ is a meromorphic function of $H$ alone. In the second case every autonomous first integral is a meromorphic function of $K,\ell$.
\end{maintheorem}

For two rods the first assertion answers the question of Ramis as recorded by Salnikov \cite{Sa}. Salnikov computes monodromy numerically. For equal lengths and equal masses Hendrick \cite{He} reports a computer-assisted transverse homoclinic orbit and real-analytic non-integrability on specified energies. Our functions are global on the complex phase space. The time disc may shrink, since we can arrange that the complex return paths fit inside it. See also the analytic obstruction of Burov \cite{Bu}, the perturbation analysis of Dullin \cite{Du} and the different mechanical systems in \cite{SS,Sz}. For three rods the absence of a complete commuting set would still allow a second integral. We exclude even one. Our proof uses closed paths in complex time, as in the work of Ziglin \cite{Zi}. We use arbitrarily small displacements of an open set of motions.

The deduction of the global assertion from the differential one is useful here. On every energy level the velocities over $V\ne H$ form smooth connected affine quadrics of dimension $n-1$. They vary locally trivially over a connected complex base (remove the degeneracy and potential divisors). Through such a point $H$ has a local section. Local meromorphic functions of $H$ agree along this connected open part of the fibre and the sections give a meromorphic function at every energy. Equality on the remaining phase space follows by continuation.

\begin{corollary}\label{m:fields}
With gravity the field of meromorphic first integrals is the pullback of the meromorphic functions on $\mathbb C$ by $H$. Without gravity it is the pullback of those on $\mathbb C^2$ by $(K,\ell)$. For holomorphic first integrals use entire functions in the same variables, and the rational fields are respectively $\mathbb C(H)$ and $\mathbb C(K,\ell)$.
\end{corollary}
\begin{proof}
In the first case use the connected quadrics above. For the second write $(h,j)$ for the prescribed energy and momentum. Let $I$ be the squared kinetic norm of common rotation. This nonconstant Laurent polynomial is the sum of the diagonal entries of $A$ and the cross terms $2A_{ab}\cos(\theta_a-\theta_b)$ for $a<b$. Over $I\ne0$ fix the rotational velocity $j/I$. In the orthogonal complement the squared speed must equal $2h-j^2/I$. Outside the origin of the target this is nonzero on a dense open set of positions, giving local sections through submersion points. For $n\ge3$ the resulting smooth affine quadrics are connected.

For two rods use $a,b,d,\alpha,\Delta$ as in Section~\ref{s:free}. The two choices are
\[
 \dot\alpha^2=(2hI-j^2)/\Delta .
\]
For general $(h,j)$ continuation interchanges them around $\cos\alpha=\sqrt{ad}/b$. Indeed $\sqrt{ad}/b>1$, so the zero of $\Delta$ is simple in $\exp(i\alpha)$ and the numerator does not vanish there. Thus the two sheets form one connected cover after removing the branch and pole divisors. The local meromorphic functions obtained in submersion charts agree for general target values, hence on overlaps everywhere off the origin. Hartogs extension for meromorphic functions fills the origin. The argument with holomorphic functions is identical.

For rational functions we can also work over the algebraic closure of the target function field. The same nonsingular quadrics are irreducible and the simple pole in the two-rod calculation prevents a square. Thus the generic fibre is geometrically integral on the indicated dense open set. The target function field is algebraically closed in the phase function field: a proper finite extension would split into several factors on extending scalars. The differential identities in Theorem~\ref{m:plane} imply algebraicity by the characteristic-zero differential criterion, proving the assertions.
\end{proof}

\begin{corollary}\label{c:product}
On a product of independently moving planar chains with gravity, each with at least two rods, every meromorphic first integral, also with time dependence, is a meromorphic function of the individual energies. More generally, adjoining one such chain to a holomorphic flow on a complex manifold adds just its energy as a parameter to the meromorphic first integrals.
\end{corollary}
\begin{proof}
Substitute a local solution of the other flow, with arbitrary initial data. As meromorphic identities this substitution works jointly in the data and time by the local flow theorem. For general data apply Theorem~\ref{m:plane} on the whole chain space and a small disc. Equivalently one can keep the data as auxiliary variables in the proof below. At time zero the differential in the chain variables is proportional to $dH$. The connected quadrics and local sections above give joint meromorphic descent with the remaining variables, and the remaining equation is the first integral equation of the other flow. Iterate for a product.
\end{proof}

\section{A rank test for analytic continuation}\label{s:test}
A loop in complex time along which nearby solutions continue gives a symplectic map of initial states. All such maps preserve $H$ and every meromorphic first integral. In coordinates depending on a small complex parameter $\sigma\ne0$ the maps below extend to $\sigma=0$ as the identity. A first integral in the same coordinates can have an essential singularity there.

\begin{lemma}\label{l:rank}
In $d+1$ state coordinates let $D_{j,i}$, $1\le i\le d$, be holomorphic displacements on a common product of polydiscs of states and auxiliary parameters and a disc about $\sigma=0$. For $\sigma\ne0$ suppose the maps $x\mapsto x+D_{j,i}$ preserve two functions with generically independent state differentials, locally jointly meromorphic on the punctured family. Suppose
\[
 D_{j,i}=O(\sigma^{e_{j,i}}),\qquad b_j=\min_i e_{j,i}\longrightarrow\infty,\qquad \max_i e_{j,i}=O(b_j),
\]
and the displacements are uniformly bounded on a common product with a disc in $\sigma$. Then on any compact subset in the other variables, every coefficient of order $o(b_j)$ of
\[
 \det(T,D_{j,1},\ldots,D_{j,d})/\sigma^{\sum_i e_{j,i}}
\]
for any fixed holomorphic column $T$ has sup norm with $b_j$-th root tending to zero. The assertion holds also for any fixed finite choice of such determinants.
\end{lemma}
\begin{proof}
On smaller products the normalized columns are bounded by $C^{b_j}$ by Schwarz's lemma. At each regular point with $\sigma\ne0$ choose a fixed linear combination $F$ of the two functions with $dF\ne0$ annihilating $T$ there. For large $j$ Taylor's formula gives $dF(D_{j,i})=O_F(|D_{j,i}|^2)$ since the displacements tend to zero for $|\sigma|$ sufficiently small. Expanding along this row bounds the normalized determinant by $C_F C_1^{b_j}|\sigma|^{b_j}$ for $|\sigma|<1$. The constants $C_F$ may depend arbitrarily on the point.

Take the logarithm divided by $b_j$. These plurisubharmonic functions are locally uniformly bounded above, and their pointwise upper limit is at most $\log C_1+\log|\sigma|$ almost everywhere. On a compact subset of $0<|\sigma|<2r$ the upper limit of their suprema is at most $\log(2r C_1)$. Indeed take a converging sequence of maximizing points and apply the submean inequality on balls of a fixed small radius there, followed by reverse Fatou (equivalently average with a smooth radial kernel). The common upper bound allows the centres of the balls to vary. Cauchy's estimate on $|\sigma|=r$ now costs $r^{-o(b_j)}$. Let $r$ decrease to zero.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(2.75,2.25)}]
\fill[PaleBlue] (0,0) circle (1.82);
\draw[Blue,thick] (0,0) circle (1.82);
\draw[Teal,thick] (0,0) circle (1.02);
\draw[->] (-2.15,0)--(2.3,0) node[right] {$\Re\sigma$};
\draw[->] (0,-2)--(0,2.1);
\draw[Rust,thick] (.92,.46) circle (.47);
\fill[Rust] (.92,.46) circle (.045);
\node at (-1.33,1.56) {$2r$};
\node at (-.84,.91) {$r$};
\node[align=center] at (0,-2.37) {Submean estimate on a ball\\with centre on $|\sigma|=r$};
\end{scope}
\begin{scope}[shift={(6.2,1.2)}]
\draw[Ink,thick] (-.25,0)--(5.6,0);
\draw[Blue,very thick,domain=0:5.3,samples=60] plot(\x,{0.105*\x*\x});
\draw[->,Teal,very thick] (0,0)--(3,.945) node[midway,above left] {$D$};
\draw[<->,Rust,thick] (3,0)--(3,.945) node[midway,right] {$O(|D|^2)$};
\fill[Ink](0,0)circle(.055) node[below] {$x$};
\fill[Ink](3,.945)circle(.055) node[above left] {$x+D$};
\node[Blue] at (3.2,2.56) {$F=F(x)$};
\node at (4.65,-.22) {$\ker dF_x$};
\node[align=center] at (2.7,-1.32) {A preserved level gives one\\extra power of the displacement};
\end{scope}
\end{tikzpicture}
\caption{The determinant estimate. On the right a real section illustrates Taylor's inequality. On the left averaging precedes coefficient extraction. The radius can tend to zero after the order tends to infinity.}
\end{figure}

We use $2n-1$ displacements with $H$ and $F$ as functions. Time is an auxiliary parameter. Continuing around a loop based at this time preserves $F$ by the transport equation. If $d_x F\wedge dH$ is nonzero somewhere, independence holds generically in every open chart. Taking coordinate columns for $T$, it therefore suffices to exhibit a maximal minor of the normalized displacements with a coefficient of bounded order at least $c^{b_j}$ on some compact set, $c>0$. Once $d_x F\wedge dH=0$, the equation gives $\partial_tF=0$.

\paragraph{Producing small maps.}
For maps $P,Q$ within $\delta/8$ of the identity on a polydisc of radius $r$, the inverse function theorem by contraction on smaller polydiscs and Cauchy's estimate applied to $PQ-QP$ give
\[
 \|[P,Q]-1\|_{r-\delta}\le C\delta^{-1}\|P-1\|_r\|Q-1\|_r ,
 \qquad [P,Q]=PQP^{-1}Q^{-1}.
\]
Changing the numerical fraction to a smaller dimension-dependent constant is harmless. With $C_{j+1}=[C_j,C_{j-1}]$ take losses $\delta_j=c2^{-j}$ of sum less than half the available radius. Initial errors small enough give errors at most $a4^{-j}$ by induction for a sufficiently small $a$, since the bound at the next step is at most $4Ca^2 8^{-j}/c$. Hence all words are defined on a common product, also after any bounded number of further commutations with a fixed finite list of small maps. This is the local commutator estimate used in \cite{Gh}.

If $P,Q$ have first displacements $\sigma^a X_f,\sigma^b X_h$, the commutator has coefficient $\pm X_{\{f,h\}}$ in order $a+b$ by Taylor expansion. To compute a first displacement from a Lagrangian perturbation $\epsilon L_1$, the Hamiltonian perturbation is $-L_1$ on the unperturbed velocities. Variation of constants conjugates its vector field by the unperturbed symplectic motion. Thus on a loop where the latter returns identically the generator is $-\oint L_1\,ds$. Terms of earlier order holomorphic through the enclosed disc can be included in the unperturbed motion, which still returns there for small parameters. This argument applies to a circle with a path to it and back.

\section{Alternating rods}\label{s:alt}
Use $r=\lfloor n/2\rfloor$ pairs, leaving the first rod aside for odd $n$. In the remaining chain call the odd places $U$ and the even places $Z$, in order, and put $B=A_{ZU}$, $D=B^{-1}$. Write $R$ for the possible first rod. Use the following coordinates, with the subscript on a vector denoting restriction and $z^{-1}$ taken entrywise:
\[
 X^t=z_Z^t+z_{R\cup U}^t A_{(R\cup U)U}D,\qquad
 k=z_U^{-1}+D A_{Z(R\cup Z)}z_{R\cup Z}^{-1}.
\]
Write $\epsilon_m=z_{U_m}$ and $e_i=1/z_{Z_i}$. Completing the product in $2K$ leaves the matrix
\[
 S=A_{(R\cup U)(R\cup Z)}-A_{(R\cup U)U}D A_{Z(R\cup Z)}
 =\begin{pmatrix}I&\beta\\0&\delta\end{pmatrix},
 \qquad S^{-1}=(A^{-1})_{(R\cup Z)(R\cup U)} .
\]
The first row and column are omitted in even dimension. Indeed $A^{-1}$ is tridiagonal with positive diagonal $(m_j^{-1}+m_{j-1}^{-1})/l_j^2$ and negative off-diagonal $-1/(m_jl_jl_{j+1})$, where $m_0^{-1}=0$. The block $(A^{-1})_{ZU}$ is upper bidiagonal with negative diagonal and superdiagonal. Complementary minors give invertibility of $B$, and $\delta$ is upper triangular with every entry on and above the diagonal nonzero. For odd $n$ the first column of $S^{-1}$ is supported at its top, $I=m_1l_1^2$, and $\beta$ is a nonzero multiple of row one of $\delta$. For both parities
\[
 D=(A^{-1})_{UZ}-J_U\delta(A^{-1})_{ZZ}.
\]
Here $J_U$ is the positive diagonal block $(A^{-1})_{UU}$, with its Schur correction $- (A^{-1})_{U1} I (A^{-1})_{1U}$ in the odd case. This follows by eliminating the first row and column of $A^{-1}$ before taking blocks of the inverse of the remaining principal submatrix of $A$. For $m<i$ only the product term contributes. On the diagonal let $w=(A^{-1})_{Z_i U_i}<0$. Then $D_{ii}=w-(J_U)_{ii}(A^{-1})_{Z_i Z_i}/w>0$ by the positive two by two principal minor after the indicated elimination. Thus $D_{mi}\ne0$ for $m\le i$. For odd $n$ put $C=A_{1U}D$, $\chi=D A_{Z1}$, $M=A_{UU}D$. The block inverse formula gives
\[
 C=-\beta(A^{-1})_{ZZ},\qquad
 \chi=-I(A^{-1})_{U1},
\]
where the second identity also follows by multiplying $A$ by column one of its inverse. Hence all $C_i$ are nonzero and $\chi$ is supported at its nonzero first entry.

Put $x=\sigma X$, $k_*=\sigma k$, and let $s$ be time in a unit such that the coefficient $g/l_1$ becomes $\lambda$. For $g>0$ any positive $\lambda$ is possible. A change of time multiplies the corresponding initial velocities by a scalar and carries any first integral to one of the rescaled problem. Complex nonzero $\lambda$ can be used with a local square root. Primes denote $s$ derivatives. At generic $x,k_*$ the coordinate change is invertible by the implicit function theorem, since
\[
 \epsilon_m=\frac{\sigma}{k_{*m}}+\frac{\sigma^2\chi_m}{z k_{*m}^2}+O(\sigma^3),\qquad
 e_i=\frac{\sigma}{x_i}+\frac{\sigma^2 C_i z}{x_i^2}
 +\sigma^3\left(\frac{C_i^2 z^2}{x_i^3}+\sum_m\frac{M_{mi}}{k_{*m}x_i^2}\right)+O(\sigma^4),
\]
where $z=z_1$ in the odd case and terms involving $z$ are omitted in the even case. These expansions follow by solving the two reciprocal equations with $\epsilon_m/\sigma,e_i/\sigma$ as unknowns.

The Lagrangian multiplied by $\sigma^2$, in the new time units, has twice its value equal to
\begin{equation}\label{eq:split}
 x'^t B k_*'+\sigma\lambda\,L(x,k_*)+
 \sigma^2\left[I\big(z'(1/z)'+\lambda(z+1/z)\big)
 +\sum_i \beta_i(z'e_i'+\lambda e_i)
 +\sum_{mi}\delta_{mi}\epsilon_m'e_i'\right].
\end{equation}
Here $L=x^t A_{Z1}+A_{1U}k_*$, and for even $n$ omit the $I$ and $z'$ terms and take $\beta$ equal to row one of $\delta$. This follows by completing the linear potential with the same two coordinate equations. In the odd case the rotor momentum is divided by $\sigma^2$. Its bracket is then $\sigma^{-2}$ times the ordinary bracket for the single rod. The limiting motions are
\[
 x_i=p_i(s-s_i),\qquad k_{*m}=q_m(s-t_m),\qquad
 \{k_{*m},p_i\}=\{x_i,q_m\}=2D_{mi}.
\]
Here $p=B^{-t}$ times twice the $k_*$ momentum and $q=B^{-1}$ times twice the $x$ momentum. The remaining rod has $u=z'/z$ at $\sigma=0$, with
\[
 (\log z)'=u,\qquad u'=\lambda(z^{-1}-z)/2,\qquad \{\log z,u\}_0=-1/I .
\]
For positive $\sigma$ and in the complex continuation $u$ denotes minus its divided logarithmic momentum over $I$. After dividing the rotor equation by $\sigma^2$ all equations are holomorphic near zero away from the indicated zeros. Use a fixed base time different from every $s_i,t_m$. Choose distinct times, loops around them and small $|\lambda|$ so the limiting finite motion is holomorphic on the time disc in use.

The physical time increment is $\eta\,ds$, where $\eta^2=\lambda l_1/g$. The paths in $s$ have bounded length, so for small $|\lambda|$ they fit, after this change, into the given time domain for all starting times in a smaller disc. Local branches of $\eta$ suffice on the punctured $\lambda$ disc.

Quotient the limiting motions by translation of $s$. Use $p,q,s_i,t_m$ with one $s_i$ set to zero, and for odd $n$ the remaining rod state at that shifted origin. This convention is only for the limiting constants of motion. The loops still start at regular points. We seek $2n-1$ independent differentials on this quotient, allowing the limiting energy to vary. Pullback to the initial states preserves independence. In the odd case the change of rod state to its value at the shifted origin is symplectic at fixed particle parameters, so it preserves the vertical bracket.

\section{An even number of rods in gravity}\label{s:even}

Take $\lambda\ne0$. Around $s_i$ the first singular term comes from $\lambda\beta_i e_i$, and around $t_m$ it comes from $\delta_{mi}\epsilon_m'e_i'$. Thus the leading Hamiltonians, with nonzero constant factors suppressed, are
\begin{equation}\label{eq:eg}
 H_i=1/p_i\quad(\sigma^3),\qquad
 G_m=\sum_{i\ge m}\frac{\delta_{mi}}{q_m p_i(t_m-s_i)^3}\quad(\sigma^4).
\end{equation}
Indeed the residue at $t_m$ of $(1/k_{*m})'(1/x_i)'$ is $-2/(q_m p_i(t_m-s_i)^3)$. All these functions commute with the limiting energy.

\paragraph{Two sequences of differentials.}
Let $p=p_r,\ q=q_r,\ y=p k_{*r}-q x_r=pq(s_r-t_r)$. Start the commutator recurrence with the maps for $G_r,H_r$. Since $\{p,y\}=-2D_{rr}p$, $\{q,y\}=2D_{rr}q$, the successive Hamiltonians are
\[
 W_j=c_j p^{-a_j}(pq)^{2b_j}y^{-\rho_j},\qquad
 (a_0,b_0)=(0,1),\quad(a_1,b_1)=(1,0),\quad
 \rho_j=4b_j+a_j-1 .
\]
The pairs add at each step and the orders are $e_j=3a_j+4b_j$. The multiplier in $c_{j+1}/(c_jc_{j-1})$, up to sign, is $2D_{rr}$ times
\[
 \rho_{j-1} a_j-\rho_j a_{j-1}
 =(-1)^{j-1}4-(a_j-a_{j-1}).
\]
The first value is $3$. Thereafter $a_j-a_{j-1}=a_{j-2}$, a Fibonacci number, so the multiplier never vanishes. In particular on a fixed compact neighbourhood avoiding the zeros and poles, $|W_j|\ge c^{e_j}$ for some $c>0$, by multiplying the recurrence.

Write $L_j=d\log W_j$ and use $\{\log W_j,h\}$ for the bracket with a local logarithm. The deep words $j,j-1$ give these covectors after division by $W_j,W_{j-1}$. By taking their commutators with any fixed word with leading Hamiltonian $h$ we also obtain
\[
 d\{\log W_j,h\}
\]
after division by $W_j$ and subtraction of $\{\log W_j,h\}L_j$. We can take linear combinations at the point, without requiring them to be return maps. With $h=H_r$, the bracket is a nonzero constant times $\rho_j/(p y)$, giving $d\log(p y)$. Together with $L_j,L_{j-1}$ this recovers $d\log p,d\log q,d\log y$ for all large $j$. Indeed in the basis $d\log p,d\log(pq),d\log y$ the last two rows are $(-a_i,2b_i,-4b_i-a_i+1)$. Modulo $d\log(py)$ the determinant is $\pm2(b_j-b_{j-1})$. For $r=1$ we already have the required span.

\paragraph{Recovering all times and speeds.}
Take $h$ to be the result of bracketing $G_m$ successively $k$ times with $\sum_h v_h H_h$. After fixed nonzero normalizations it is
\[
 \sum_{i\ge m} f_{mi} A_{mi}^k,\qquad
 f_{mi}=\frac{\delta_{mi}}{q_m p_i(t_m-s_i)^3},\qquad
 A_{mi}=\frac{\sum_h v_h D_{mh}/p_h^2}{q_m(t_m-s_i)} .
\]
This follows by differentiating in $k_{*m}$ while holding the speeds fixed. Expanding the linear combination gives ordinary bracket words. Put $J=\log W_j$. From $d\{J,h\}$ for $0\le k<3r$ we recover
\[
 f_{mi}\{J,A_{mi}\}\,d A_{mi}
\]
for each $i$. Indeed for a polynomial $P$ the coefficient of $P''(A_{mi})$ in $d\{J,f_{mi}P(A_{mi})\}$ is this covector, and Hermite interpolation prescribes the first three Taylor coefficients independently at distinct nodes.

For $m<r$ choose $v$ first supported at $r$. The factor $\{J,A_{mi}\}$ is nonzero generically, even after dividing by $e_j$ and taking the limit. To see this let $t_m$ go to infinity at fixed other times and speeds. The logarithmic derivative of $q_m(t_m-s_i)=-k_{*m}-q_m s_i$ at initial time zero under $J$ tends to zero, whereas $\{J,\log p_r\}$ is a nonzero multiple of $\rho_j/y$. Here $\rho_j/e_j$ has positive limit by the Fibonacci recursion. For $m=i=r$ use $A_{rr}\propto1/(p y)$ and $\rho_j-a_j=4b_j-1$. Thus a fixed basis of $v$'s close to this first choice gives all the differentials
\[
 d\log(p_h^2 q_m(t_m-s_i))\qquad(i\ge m,\ D_{mh}\ne0).
\]
These recover every $d\log p_h$ by taking differences for $m=1$. Fix the time origin at $s_r$. We know $q_r,t_r$ differentially. For $m=1$ we know $q_1(t_1-s_i)$ differentially for every $i$, and hence all $q_1 s_i$. For $1<m<r$ the differences using $i=m,r$ give $q_m/q_1$ differentially. There remains just the direction $E$ which scales $q_m$ for $m<r$ with weight one and $t_m$ for $m<r$ and all $s_i$ with weight minus one. We detect it without fixing the energy.

Use $m=1,i=r$ and $v$ supported at $r$. The coefficient of $P'(A)$ in the interpolation above is $d(f\{J,A\})+\{J,f\}dA$, with these indices understood. Here $EA=0$, $Ef=2f$. In the unshifted variables put $w=-k_{*1}-q_1s_r$ at time zero, so $A$ is a constant times $p_r^{-2}/w$. The bracket $\{J,w\}$ is independent of $k_{*1}$, since $J$ uses only the last pair and $r>1$. It is affine in $q_1$ at fixed last pair. Thus
\[
 \frac{E(f\{J,A\})}{fA e_j}
 =-4\{J/e_j,\log p_r\}+O(1/w).
\]
Indeed $Ew=0$, and $E$ fixes the last pair in this calculation. The bound is uniform for large $j$ since $J/e_j$ has bounded first derivatives there. Taking $t_1$ large gives a nonzero limit in $j$ at generic states. This recovers the missing direction.

All the operations after division by the two $W$'s have at most polynomial cost in $e_j$ at a fixed generic point. The nodes are fixed and distinct, and every variable divisor used above is either bounded away from zero or has a nonzero limit after normalization. Consequently some maximal minor of the uncombined columns is at least $c^{e_j}$ in absolute value, decreasing $c>0$ if needed. This follows also by expanding a unit determinant after a right inverse of the column matrix is applied. The finite list of extra words adds bounded orders to $e_j,e_{j-1}$. Lemma~\ref{l:rank} proves the assertion.

\section{An odd number of rods in gravity}\label{s:odd}
The remaining rod has a two-dimensional phase space. The particle variables are parameters in its leading bracket. To recover derivatives with respect to those parameters as well we use the following observation.

\begin{lemma}\label{l:jet}
Let a finite family of analytic Hamiltonians on a symplectic plane depend analytically on parameters $b$ in a ball, with fixed area form. Suppose the vector fields of their Lie algebra span all vertical first jets at generic points (values and traceless derivatives in area coordinates). Suppose no vector field projecting to a nonzero field in the parameter ball commutes locally with all the generators on any open set. Then at generic points the Lie algebra spans all first jets of vertical Hamiltonian fields, including arbitrary derivatives of their values with respect to $b$.
\end{lemma}
\begin{proof}
Work where all the ranks are maximal, using a finite list of fields witnessing the ranks. For fields whose vertical first jet vanishes, the attainable parameter derivatives form a subspace of $\operatorname{Hom}(T_b,\mathbb C^2)$. Bracketing with fields vanishing at the point shows invariance under left multiplication by $\mathfrak{sl}_2$, hence by all matrices. The subspace is therefore all matrices whose rows belong to one subspace of $T_b^*$. If proper, let $v\ne0$ annihilate those rows.

On fields vanishing at the point, differentiation in $v$ now depends only on the vertical derivative $M$. The resulting linear map $l$ satisfies $l([M,N])=Ml(N)-Nl(M)$ by the bracket formula. It has the form $l(M)=M a$: subtract this expression to kill $l$ on $\operatorname{diag}(1,-1)$, then the two off-diagonal units have weights $\pm2$, absent on $\mathbb C^2$. There is thus a unique lift $(v,-a)$ killing the derivatives of all fields vanishing at the point. The space of these lifts is invariant under the local flows of the generators. Indeed pushforwards of Lie fields have convergent Lie series locally, so their jets lie in the same jet spaces, and the lifting condition is intrinsic at a zero. As the flows are transitive locally in each plane, the projected subspace of $v$'s is constant there. Choose a local analytic section of it depending only on $b$, using a transverse slice. Its unique lift is invariant, contradicting the hypothesis.
\end{proof}

\paragraph{The generators.}
Take $s_1=0$ as time origin and write $z,u$ for the state of the first rod there. Let $Z(s)$ denote its limiting solution with $Z(0)=z$. Put $T_{mi}=t_m-s_i$. From \eqref{eq:split} the Hamiltonians at $s_i$ in order $\sigma^3$ and the rod-dependent ones at $t_m$ in order $\sigma^5$, up to constant multipliers, are
\begin{align}
 A_i&=(Z''(s_i)-\lambda)/p_i,\label{eq:ai}\\
 B_m&=\frac1{q_m}\sum_i\left[
 \beta_i M_{mi}\frac{Z''-\lambda}{x_i^2}+\delta_{mi} C_i
 \left(\frac{Z}{x_i^2}\right)''\right]_{s=t_m}
 +\frac{\chi_m}{q_m^2}\sum_i\delta_{mi}
 \left[\left(\frac1Z\left(\frac1{x_i}\right)''\right)'\right]_{s=t_m}.\label{eq:bm}
\end{align}
For \eqref{eq:bm} integrate the term with $e_i'$ by parts against $Z'$, and the two products in $\epsilon_m'e_i'$ by parts against the factor with a pole at $t_m$. The coefficient of $1/k_{*m}^2$ differentiates its other factor once. The earlier singular term at $t_m$, in order four, depends only on the particle. In particular its field has order four on the particle and vanishes on the rod. In forming the Legendre transform, products of this term with a term of order three have order at least seven since the contraction is in particle momenta. Earlier regular perturbations change the particle by $O(\sigma)$ independently of the rod through order two, and the rod by $O(\sigma)$. A change of the particle in order four feeds into the rod equation first in order five. This proves the stated leading rod field in order three at $t_m$.

More explicitly, for an order $e$ word below its leading components on the rod and particle have orders $e,e+2$ and are $X_h^0,X_h^*$, using the respective brackets with the same $h$. These components are computed before choosing the time origin, so $Z$ is evaluated from the initial data at the varying times. The assertion holds for $A_i$ with $e=1$. For $B_m$ with $e=3$ there is in addition a particle term of order four independent of the rod, and the order five particle term can have a rod-independent summand. To see the assertion for the mixed derivatives, the symplectic form is $\sigma^2\omega_0+\omega_*$, so at order five its mixed preservation equation determines the rod derivatives of the particle component from the particle derivatives of the order three rod component. In every bracket of two generators the extra terms disappear at the indicated orders: the order four term has zero rod derivative. Taylor expansion of the commutator therefore gives orders $e+e',e+e'+2$ for the paired components and Hamiltonian $\pm\{h,h'\}_0$. Equivalently, one can use the formal logarithm of each map, whose coefficients are symplectic vector fields: modulo any power of $\sigma$, powers of the substitution operator are polynomial in the integer exponent by the binomial formula, and differentiation at exponent zero gives the derivation and symplectic identities. Further commutators have strictly higher orders. Thus for all words involving a bracket the differentials of the leading rod Hamiltonians in \emph{all} variables are available. A particle-only term of order five in a generator contributes zero in this bracket.

\paragraph{Vertical jets.}
Treat $p,q,s_i,t_m$ subject only to $s_1=0$ as parameters. First set $\lambda=0$. Write $a=A_1=zu^2/p_1$ and $t=t_1$. Then
\begin{align}
 A_i&=a(p_1/p_i)e^{us_i},\\
 B_m&=a e^{u t_m}R_m(u)+\mathbf1_{m=1}a^{-1}e^{-ut}S(u).
\end{align}
Here $R_m$ is a Laurent polynomial of degrees $-2$ through $0$ whose coefficient at $-2$ is
\[
 \frac{6p_1}{q_m}\sum_{i\ge m}\frac{\delta_{mi} C_i}{p_i^2 T_{mi}^4},
\]
and $S$ is $u^2$ times a linear polynomial with both coefficients nonzero generically, by the last sum in \eqref{eq:bm}. Each indicated sum is nonzero by taking a pole in $t_m$.

As $\{a,u\}_0=-a/I$, the repeated brackets with $a$ give the Taylor coefficients in $h$ of $B_1(a,u+ha)$ up to constants. Their first and second differentials in $a,u$ span all five coordinates. Indeed a relation among the five partial derivatives of this profile separates its two exponentials over the rational functions of $h$. For $a^{-1}F(u+ha)$, $F(x)=e^{-tx}S(x)$, the second $a$ derivative alone has degree five after removing the exponential. The remaining four reduce, with $D_t=d/dx-t$, to
\[
 -S+xD_tS,\quad D_tS,\quad xD_t^2S,\quad D_t^2S .
\]
In a relation with coefficients $A,B,C,D$, degrees four, zero and one give $C=A/t,\ D=0,\ B=-C$. Writing $S=x^2(a_0+b_0x)$, degree three then gives $-3b_0A=0$. This proves vertical jet surjectivity, which persists for small $\lambda$.

\paragraph{The symmetries at zero field.}
Let $Y$ commute with the vertical generators and project to the parameter space. Its vertical divergence $c$ is constant on each plane, since the generators preserve area and span the plane. Thus for each generator $h$, $Yh=ch+\text{constant}$ on that plane by contraction of the area form. In $(a,u)$ the area is proportional to $da\,du/a$, so
\[
 Ya=ca+d,\qquad Yu=(c+d/a)u+f(a).
\]
In $YB_1-cB_1$ the coefficient of $u^4e^{-ut}$ gives $Yt=-t(c+d/a)$, whence $d=0$. The coefficient at $u e^{-ut}$ now gives $f=0$ by the double zero of $S$. Comparing the exponential terms for the $A_i$ and $B_m$ yields
\[
 Ys_i=-cs_i,\qquad Yp_i=b p_i,\qquad Yt_m=-ct_m .
\]
For $B_m$ use its nonzero highest Laurent coefficient to compare the exponent. Comparing the coefficient at $-2$ of $R_m$ gives $Yq_m/q_m=2c-b$. Thus every possible lift at zero field has weights
\[
\begin{array}{c|rrrrrr}
 &p_i&q_m&s_i,t_m&z&u&a\\ \hline
 Y_0&b&2c-b&-c&b-c&c&c .
\end{array}
\]
The coefficients $b,c$ may vary with the parameters. They represent rotation and change of speed.

\paragraph{Gravity removes both symmetries.}
If the full jet rank failed identically for small $\lambda$, the lifting argument of Lemma~\ref{l:jet} would give a commuting lift depending meromorphically on $\lambda$ at zero. Here are details of this parameter step. On a fixed slice through a generic point impose the linear conditions for a lift on first jets, in the form $Y X=M X$ for every vertical generator and Lie field $X$, with an unknown two by two matrix $M$ (the derivative of the vertical part of the lift). To justify the finite reduction, choose a largest nonzero jet minor on the product including $\lambda$, and take a slice where its first nonzero Taylor coefficient at zero stays nonzero. For all small nonzero $\lambda$ the same columns span throughout a smaller product. The vertical rank five already holds up to zero. The coefficients are analytic in $\lambda$, so elimination gives a nonzero solution meromorphic at zero. Scale by a power of $\lambda$ to give a nonzero limit of its projected vector. The lift and $M$ are bounded there by vertical jet surjectivity, which also gives uniqueness. At every neighbouring point of the plane the projected vector is unchanged by transport. Solve there for the vertical value and $M$ using five independent vertical jets, an invertible system even at zero. This gives an analytic extension after clearing the projected denominator, and uniqueness makes it the invariant lift for $\lambda\ne0$. Thus, after normalization, $Y=Y_0+\lambda Y_1+\cdots$.

Use $(a,u)$ defined at zero field as fixed coordinates. The correction to $A_1$ is $-(z^2+1)/(2p_1)$. Hence $Y_1 a$ is rational in $u$ for fixed $a$, by $YA_1=cA_1+d$. The divergence equation makes $Y_1 u$ rational in $u$ plus a multiple of $\log u$ and an integration constant. In fact the powers in the correction are $0,-4$, so no logarithm is needed. In the first variation of $YB_1-cB_1$ these terms can produce only the exponentials $e^{\pm ut}$ and a constant.

On the other hand, differentiating $(\log Z)''=\lambda(Z^{-1}-Z)/2$ gives
\[
 \partial_\lambda\log Z(s)|_0=
 \frac{z^{-1}(e^{-us}-1+us)-z(e^{us}-1-us)}{2u^2}.
\]
The coefficient of $e^{-2ut}$ in $\partial_\lambda B_1|_0$ therefore comes solely from replacing $1/Z$ in the last term of \eqref{eq:bm} by $-z^{-2}e^{-2us}/(2u^2)$. It is nonzero, since the derivative on the exponential gives $-2u$ times a nonzero rational sum. In the weights of $Y_0$, differentiation in $s$ increases weight by $c$, and $x_i$ has weight $b-c$. Hence the negative second harmonic has weight $-b$ from $q_1^{-2}$, $z^{-2}u^{-2}$, $1/x_i$ and three derivatives.

The positive second harmonic comes from replacing $Z$ by $-z^2e^{2us}/(2u^2)$ in the first sum of \eqref{eq:bm}. It has weight $b-2c$. It too is nonzero. After taking out $-z^2e^{2ut}/(2u^2q_1)$, the constant coefficient in $u$ is
\[
 6\sum_i\delta_{1i} C_i/(p_i^2 T_{1i}^4),
\]
nonzero by its pole at $t=s_1$. Both exponentials are unchanged by $Y_0$ since $Y_0(ut)=0$. Their coefficients in the first variation of the symmetry equation must vanish separately by independence over rational functions of $u$ at fixed $a$. This requires $-b=c$ and $b-2c=c$, forcing $b=c=0$. The projected limit was nonzero. Thus the full jet rank holds, witnessed by a finite minor nonzero on a punctured neighbourhood of zero in $\lambda$ at a generic state.

\paragraph{Quantitative use of the jets.}
Take the deep words starting with $A_1,B_1$, of orders $e_0=1,e_1=3,e_{j+1}=e_j+e_{j-1}$, and denote their leading Hamiltonians by $W_j$. On a compact set of full jet rank we need
\begin{equation}\label{eq:lower}
 \sup |d_{\rm rod} W_j|\ge c^{e_j}.
\end{equation}
At $\lambda=0$ take the term of lowest power of $z$ in each bracket, starting with the positive term in $A_1$ and the negative term in $B_1$. Its factors are polynomials in $u$ times $z^\mu e^{\nu ut}$. The initial exponent pairs $(1,0),(-1,-1)$ add, and the determinant of consecutive pairs is always $\pm1$. In the bracket the leading polynomial coefficient is therefore the product of the preceding two times $\pm t/I$, since differentiation of a polynomial lowers its degree. The degree is $O(e_j)$. For large $j$ the $z$ exponent is nonzero, so the same lower bound applies to the logarithmic $z$ derivative. On small fixed circles about generic nonzero $z,u$ the supremum dominates $c^{e_j}$: multiply by a power of $z$ of order $O(e_j)$, use the polynomial Taylor bound to evaluate at zero, remove the one exponential of size between $c^{e_j}$ and $c^{-e_j}$, then use Cauchy's bound for the highest coefficient in $u$. Take the circles in a small product where a nonzero leading Taylor coefficient in $\lambda$ of the jet minor stays nonzero. By the maximum principle \eqref{eq:lower} holds on the same compact product with $|\lambda|$ a fixed small positive radius. The minor is bounded away from zero there.

At a maximizing point bracket $W_j$ with the finite list of Lie words witnessing full jets. Their linear combinations can have zero vertical field value and arbitrary traceless vertical derivative and parameter derivatives. Consequently the differentials of $\{W_j,h\}_0$ span the whole time quotient: with $X_h^0=0$ at the point they are, up to sign, $d_{\rm rod} W_j$ times the derivative of $X_h^0$. A nonzero row times traceless two by two matrices gives every row. The norm of a right inverse is bounded by a fixed constant divided by $|d_{\rm rod}W_j|$. These brackets correspond to a finite list of extra commutations of bounded orders.

For clarity, divide each displacement by its indicated power of $\sigma$, and then divide its particle rows by $\sigma^2$. The resulting limiting columns are obtained by applying the invertible direct sum of the two Poisson tensors to the pulled back differentials. The change from the quotient coordinates and the tensor both have uniformly bounded inverses on their images on the chosen compact set. Some $(2n-1)$-row minor thus has modulus at least $c_1^{e_j}$ by the right inverse estimate. Before dividing the particle rows, this is the coefficient of $\sigma^{2h}$ of that minor, where $h$ is the number of particle rows selected. There are finitely many choices, $2h\le8r$, and no motion column is used. Lemma~\ref{l:rank} completes the positive-field proof.

\begin{corollary}\label{c:sym}
For $g>0$, $n\ge2$, every closed meromorphic one-form invariant under the Hamiltonian flow is $a(H)\,dH$ for a meromorphic function $a$ on $\C$. Every meromorphic symplectic vector field commuting with the motion is $a(H)X_H$.
\end{corollary}
\begin{proof}
Let $\alpha$ be the form. Its pullback by any return map equals $\alpha$, by continuation of the local flow identity. On a small ball of regularity choose a primitive. Every sufficiently small return acts there by adding a constant to the primitive, on a smaller ball. Hence $C_j=[C_{j-1},C_{j-2}]$ preserves the primitive for large $j$, since all intermediate points then remain in the first ball.

The same conclusion holds for the further words used above. Indeed these are products of conjugates of $C_j^{\pm1}$ by a fixed finite list of maps. At a fixed point of the punctured parameter family avoid the poles both there and at the finitely many images needed for the conjugations. These exclusions have measure zero. A conjugating map carries one local primitive to another up to an additive constant, so its conjugate of a primitive-preserving map preserves the primitive. This argument uses a fixed smaller ball at each such point and all sufficiently large $j$ there. The Taylor estimate of Lemma~\ref{l:rank} requires only this pointwise conclusion. If $\alpha$ and $dH$ were generically independent the same minors would give the same contradiction. Write $\alpha=a\,dH$. Closedness gives $da\wedge dH=0$, and the connected-fibre argument in Section~1 applies. Contracting a commuting symplectic field with the symplectic form gives just such an invariant closed form.
\end{proof}

\section{Zero gravity}\label{s:free}
For two rods let $a=A_{11}$, $b=A_{12}$, $d=A_{22}$, $\alpha=\theta_2-\theta_1$, $I=a+d+2b\cos\alpha$ and $\Delta=ad-b^2\cos^2\alpha$. At $2K=1$ completion of the square gives
\[
 \dot\alpha^2=(I-\ell^2)/\Delta,\qquad
 \dot\theta_1=(\ell-(d+b\cos\alpha)\dot\alpha)/I .
\]
For small real $\ell$, on the positive branch, the change in $\theta_1$ per turn has derivative $\int_0^{2\pi}\sqrt{\Delta/I}\,d\alpha/I>0$ at zero. Irrational turns give dense orbits on the corresponding tori. A meromorphic integral is constant on the regular part of each such torus it meets regularly, by continuity from a dense orbit and continuation along it. Rescaling the velocities and using real analyticity proves the rank assertion.

For $n\ge3$ first consider the field $\cR$ of rational functions of momenta with meromorphic position coefficients. We will also use the same calculation to rule out a meromorphic primitive in this field for the horizontal complex mass moment. Write $\M$ for the phase space. In this section the scale separates only the final two rods.
\subsection*{The last two rods in null directions}

Let the first axis of the plane be the direction $e$ of the field, and write $x^\pm=x_1\pm ix_2$ for a point $x$. Let $x_j$ be the lower end of rod $j$, $N=n-2$, $y=x_N$, $m=m_{n-1}$, $M=m_{n-1}+m_n$, $l=l_{n-1}$, $\varrho=m_nl_n^2$ and
\[
\kappa=x_n^-,\qquad X=m_{n-1}x_{n-1}^++m_nx_n^+,\qquad \ve_+=x_{n-1}^+-y^+,\qquad \ve_-=x_n^--x_{n-1}^- .
\]
Let $K_\circ$ be the kinetic energy of the first $N$ rods with the masses $m_1,\dots,m_N$. Since $\dot x_{n-1}^-=\dot\kappa-\dot\ve_-$ and $m_{n-1}\dot x_{n-1}^++m_n\dot x_n^+=\dot X$,
\begin{equation}\label{eq:pnull}
\begin{gathered}
K=K_\circ+\tfrac12\dot X\dot\kappa-\tfrac m2(\dot y^++\dot\ve_+)\,\dot\ve_-,\\
\ve_+(\kappa-y^--\ve_-)=l^2,\qquad \ve_-\bigl(X-M(y^++\ve_+)\bigr)=\varrho .
\end{gathered}
\end{equation}
So the limit turns the pendulum of $n$ rods into the pendulum of $N$ rods and a free particle. With $X=\hX/\sigma$, $\kappa=\hk/\sigma$, $t=s/\sigma$,
\begin{equation}\label{eq:pexp}
\ve_+=\sigma\frac{l^2}{\hk}+\sigma^2\frac{l^2y^-}{\hk^2}+O(\sigma^3),\qquad \ve_-=\sigma\frac\varrho{\hX}+\sigma^2\frac{\varrho My^+}{\hX^2}+O(\sigma^3).
\end{equation}
At $\sigma=0$ the particle moves with $\hX=p(s-s_0)$, $\hk=q(s-s_1)$, and $\br{\hk}p=\br{\hX}q=2$. Its angular momentum is
\begin{equation}\label{eq:lstar}
\ell_*=-\tfrac i2(\hk p-\hX q).
\end{equation}
Let $\pi_j$ be the momentum of $\theta_j$ for the Lagrangian in $s$ divided by $\sigma^2$ (the physical momentum divided by $\sigma$), $\br{}{}_\circ$ the bracket in $(\theta_j,\pi_j)_{j\le N}$ and $\br{}{}_*$ the bracket in $(\hk,\hX,p,q)$. The Hamiltonian is
\begin{equation}\label{eq:H34}
\begin{gathered}
\hH=\frac{pq}2+\sigma^2K_\circ+\sigma^3\hH_3+\sigma^4\hH_4+\cdots,\\
\hH_3=\frac{m\varrho}2(y^+)'\Bigl(\frac1{\hX}\Bigr)',\qquad \hH_4\equiv\frac{m\varrho l^2}2\Bigl(\frac1{\hk}\Bigr)'\Bigl(\frac1{\hX}\Bigr)',
\end{gathered}
\end{equation}
where $\equiv$ means equality up to terms that are holomorphic at $\hk=0$, and the prime is the derivative along the free motion of the $N$ rods and of the particle.

\subsection*{Expansion of a first integral}

Use $s$ as the time and $K$ as the scaled Hamiltonian (the symplectic form is multiplied by $\sigma$). The derivative in $s$ along a motion is $\X=\sigma^{-2}\br{\cdot}{\hH}_\circ+\br{\cdot}{\hH}_*$. With $v=(y^+)'=\br{y^+}{K_\circ}_\circ$ the formula \eqref{eq:H34} gives $\X=\X_0+\sigma\X_1+\sigma^2\X_2+\cdots$ with
\begin{equation}\label{eq:X}
\begin{gathered}
\X_0=\br\cdot{K_\circ}_\circ+q\,\partial_{\hk}+p\,\partial_{\hX},\qquad \X_i=\br\cdot{\hH_{i+2}}_\circ+\br\cdot{\hH_i}_*\quad(i\ge1),\qquad\hH_1=0,\ \hH_2=K_\circ,\\
\hH_3=-\frac{m\varrho\,p\,v}{2\hX^2},\qquad \hH_4=\frac{m\varrho l^2\,pq}{2\hk^2\hX^2}+(\text{a function of the rods and of }\hX,p).
\end{gathered}
\end{equation}
The two known first integrals are
\begin{equation}\label{eq:known}
K=\tfrac12pq+O(\sigma^2),\qquad \ell=\sigma^{-1}\ell_*+\sigma\ell_\circ ,
\end{equation}
where $\ell_\circ=\sum_{j\le N}\pi_j$ is the angular momentum of the $N$ rods.

\begin{lemma}\label{lem:infinity}
Let $F\in\cR$, and let $\br FK$ be $0$ or $\sum_jm_jx_j^-$. In the coordinates $(z_1,\dots,z_N,r,u)$ with $X=1/u$, $\kappa=r/u$ the coefficients of $F$ are meromorphic at every point with $u=0$, $r\ne0$ at which $K_\circ$ is non-degenerate.
\end{lemma}
\begin{proof}
For rational $F$ there is nothing to prove. In general let $\varpi$ be the momenta of $\theta_1,\dots,\theta_N$ and $P_\kappa,P_X$ those of $\kappa,X$. Let $w=(z_1,\dots,z_N,r,\xi,P_\kappa,\kappa_*)$ and consider the motion that starts at
\[
\kappa=\frac ru,\qquad X=\frac1u,\qquad\varpi=u\xi,\qquad P_\kappa,\qquad P_X=P_\kappa(r-u\kappa_*).
\]
Follow it while $X$ runs along the ray from $1/u$ to $|X|=R$ and then along the circle to $X=R$. Here $R$ is large and fixed, and $u\to0$. By \eqref{eq:pnull} the particle acts on the rods $1,\dots,N$ with
\[
\frac{\dd\theta}{\dd X}=O(|\varpi|)+O(X^{-2}),\qquad \frac{\dd\varpi}{\dd X}=O(|\varpi|^2)+O(|\varpi|X^{-2})+O(X^{-3}).
\]

For completeness we justify the continuation and the estimate at its end. Use
$h=1/X$, $P=P_\kappa$, $b=P_X/P$ and $d=\kappa-bX$ near $P b\ne0$. In these variables put $v=\varpi$. Inverting the kinetic matrix in \eqref{eq:pnull} gives
\[
 K=2P_\kappa P_X+K_\circ+
 O(h^2 v)+O(h^4)
\]
where the first error is divisible by $h^2$ and belongs to the ideal of $v$. Indeed $d\ve_-$ has coefficients $O(h^2)$, as does $d\ve_+$, and the terms linear in $v$ come from the mixed block. Differentiation in the original particle positions gains a factor $h$ (the coefficients are analytic in $h,\kappa/X$). Consequently, with subscript $X$ denoting differentiation along the motion,
\[
 P_X^{\rm der},b_X=O(h^3v,h^5),\quad d_X=O(h^2v,h^4),\quad
 v_X=O(v^2,h^2v,h^4),\quad \theta_X=O(v,h^2),
\]
where $P_X^{\rm der}$ means the derivative of $P$. Here and below a list in $O$ denotes a sum of bounds.
Substitute $v=h^2 V$ and use $h$ as variable. For $b,d,P,\theta$ the equations are ordinary analytic equations, and $hV_h=-2V+h\,G$ with analytic $G$. Solutions with bounded $V$ exist uniquely for arbitrary other initial values at zero: integrate the ordinary equations and use $V=h^{-2}\int_0^h t^2G(t)\,dt$, a contraction on a small disc. By the inverse function theorem they form an invariant graph $v=W(h,b,d,P,\theta)=O(h^3)$.

Put $v=W+u\zeta$ on the path above and use $x=uX$. After subtracting the graph equation, the system in $(b,d,P,\theta,\zeta)$ is the free rod motion in $(\theta,\zeta)$ for time $dx/(2P)$, with the other variables fixed, plus an error bounded on compact sets by $C(|u|+|u|/|x|^2)$. This follows from the displayed bounds, since the linear coefficient of $v-W$ in the subtracted momentum equation is $O(h^2)$ and the quadratic coefficient at $h=0$ is the free one. These bounds hold with derivatives on smaller sets. In particular solutions with small $\xi$ stay in the chart by Gronwall's inequality for large $R$. The endpoint map has a limit locally uniformly in the initial parameters. Indeed split at $|X|=|u|^{-1/2}$. On the outer part the integrated error is $O(\sqrt{|u|})$. On the inner part use $h$ as variable: the limiting system is the graph flow and its normal linear equation for $\zeta$, analytic at zero since the linear coefficient is $O(h^2)$ in $X$ time. The omitted terms are $O(|u|/|h|^2)$ there with integral $O(\sqrt{|u|})$, including the bounded arc at $R$. The limit is a composition of local biholomorphisms, the free flow for time $-1/(2P)$ followed by this regular transport from $0$ to $1/R$. Denote its graph point and normal coordinate by $S(w),\zeta(w)$ and the graph in the section $X=R$ by $\mathcal W$.
Near a point of $\mathcal W$ write $F=F_1/F_2$ with holomorphic $F_1,F_2$, and let $b$ be the order of $F_2$ along $\mathcal W$. The leading form of $F_2$ is not zero at $(S(w),\zeta(w))$ for $w$ in an open set, and there $|F_2|\ge\mathrm{const}\,|u|^b$ at the end point. The values of $F$ at the two ends of the motion differ by $0$ or by $\int\sum m_jx_j^-\dd t=O(|u|^{-2})$. So $F$ is $O(|u|^{-b-2})$ at the starting point, and by Riemann's theorem it is a meromorphic function of $(w,u)$ at $u=0$. Recover a coprime numerator and denominator up to scale by linear interpolation at finitely many generic momentum arguments in this open set. With the minimal degrees the nullspace is one-dimensional, by cross multiplication and the polynomial identity theorem. The change from $(\xi,P_\kappa,\kappa_*)$ back to momenta is rational, so normalized coefficients extend meromorphically near some point of $u=0$.
For clarity we give the continuation argument across the divisor (compare \cite{Le}). Consider one normalized coefficient on the punctured product. Away from base points where a whole punctured fibre is polar, choose a circle in $u$ free of poles on a small base neighbourhood. The negative Laurent coefficients on this circle are holomorphic on that neighbourhood. Where extension to zero is already known, their Hankel matrix has finite rank, since the principal parts of the finitely many poles inside the circle give a rational negative tail. Here a pole at zero contributes a finite sequence. By Baire and the identity theorem all minors above some size vanish throughout the neighbourhood. Finite Hankel rank over the field of meromorphic base functions gives a linear recurrence among the columns, hence a rational negative tail in $1/u$ there. Adding the regular Taylor part and using uniqueness on the annulus extends the coefficient. Overlapping neighbourhoods propagate extension along the base. Locally the unused base points are contained in a proper analytic set, by intersecting the polar set with one generic constant $u$ slice. One can propagate off that set since its complement is connected, then apply meromorphic Hartogs extension across its intersection with $u=0$, of codimension at least two.
\end{proof}

So every $F$ as in Lemma \ref{lem:infinity} is a series $F=\sum_{j\ge j_0}\sigma^jF_j$. The $F_j$ are rational in the momenta $\pi_1,\dots,\pi_N,p,q$, with coefficients meromorphic in $(z_1,\dots,z_N,\hk,\hX)$ for $\hk\hX\ne0$. Since $F$ does not depend on $\sigma$,
\begin{equation}\label{eq:hom}
F_j(z,\lambda\hk,\lambda\hX,\pi/\lambda,p,q)=\lambda^{-j}F_j(z,\hk,\hX,\pi,p,q).
\end{equation}
In particular $F_j$ has at most a pole at $\hX=\infty$ when $\hk/\hX$ tends to a generic value.

\begin{lemma}\label{lem:secular}
Let $f,f_*$ be meromorphic on the phase space of a pendulum without a field, with $\dot f=f_*$ and $\dot f_*=0$. Then $f_*=0$.
\end{lemma}
\begin{proof}
On the real phase space $f(x(t))=f(x(0))+t\,f_*(x(0))$ for almost every motion. The levels of $K$ are compact and the motion preserves the Liouville measure, so by Poincar\'e's recurrence theorem $|f|$ returns to bounded values at arbitrarily large times. Hence $f_*=0$.
\end{proof}

\begin{lemma}\label{lem:invariant}
Let $G$ have the coefficient regularity and rational momentum dependence just established, satisfy \eqref{eq:hom} and $\X_0G=0$. Then $G$ is a function of the state of the $N$ rods and of $p$, $q$, $\kp=\hk-(q/p)\hX$, and $\br G{K_\circ}_\circ=0$.
\end{lemma}
\begin{proof}
Fix $\kp,p,q$, which are constant along $\X_0$, and expand at $\hX=\infty$: $G=\sum_{i\le i_0}f_i\hX^i$ with $f_{i_0}\ne0$. Then $\dot f_i=-p\,(i+1)f_{i+1}$ along the free motion of the $N$ rods. So $\dot f_{i_0}=0$ and $\dot f_{i_0-1}=-p\,i_0f_{i_0}$, and Lemma \ref{lem:secular} gives $i_0=0$. Next $\dot f_{-1}=0$ and $\dot f_{-2}=pf_{-1}$, so $f_{-1}=0$, and in the same way $f_{-2}=f_{-3}=\dots=0$.
\end{proof}

\begin{lemma}\label{lem:key}
If $N\ge2$, assume the zero-field assertion of Theorem~\ref{m:plane} for $N$ rods. Let $F=\sigma^{j_0}(F_0+\sigma F_1+\cdots)$, $F_0\ne0$, be a series as above, with indices shifted by $j_0$, and let
\[
\X F=\sigma^{j_0}\bigl(\sigma^2a_2+\sigma^3a_3+\sigma^4a_4+O(\sigma^5)\bigr),
\]
where along generic motions of $\X_0$ the function $a_2$ is holomorphic at $\hX=0$, and $a_2,a_3,a_4$ are holomorphic at $\hk=0$. Then
\[
F_0=\chi(\tfrac12pq)\,\ell_*^{-j_0}
\]
with a rational function $\chi$ of one variable.
\end{lemma}
\begin{proof}
\emph{1. Round the time $s_0$ with $\hX=0$.} The equations of order $0$ and $1$ are $\X_0F_0=0$ and $\X_0F_1=-\br{F_0}{\hH_3}_\circ$. Follow a motion of $\X_0$ once round $s_0$. Since $F_1$ is single-valued, the residue of the right side is $0$. With $\hX=p(s-s_0)$ and $f_*=\br{F_0}v_\circ$,
\begin{equation}\label{eq:res1}
\Res_{s=s_0}\br{F_0}{\hH_3}_\circ=-\frac{m\varrho}{2p}\,\dot f_*(s_0) .
\end{equation}
So $\dot f_*=0$. By Lemma \ref{lem:invariant}, $F_0$ commutes with $K_\circ$, so $f_*$ is the derivative of $\br{F_0}{y^+}_\circ$, and $f_*=0$ by Lemma \ref{lem:secular}: $F_0$ commutes with the velocity $v$ of the end of rod $N$.

For fixed $\kp,p,q$ the function $F_0$ is a first integral of the $N$ rods. If $N=1$, it is a function of $\pi_1$, and $\br{\pi_1}v_\circ=-iv\ne0$. If $N\ge2$, it is a function of $K_\circ$ and $\ell_\circ$ by assumption. Then
\[
0=\br{F_0}v_\circ=-\alpha\dot v-i\beta v,\qquad \alpha=\frac{\partial F_0}{\partial K_\circ},\quad \beta=\frac{\partial F_0}{\partial\ell_\circ},
\]
with $\alpha,\beta$ constant along motions. If $\alpha\ne0$, then $\dot v/v$ is constant along generic motions. But when all rods are parallel, $z_j=1$, with $\sum l_j\dot\theta_j=0$ and $\dot\theta\ne0$, one has $v=0$ and $\dot v=-\sum l_j\dot\theta_j^2\ne0$, so $\dot v/v$ has a pole along the motions near this state. Hence $\alpha=0$, and then $\beta=0$. In all cases $F_0$ does not depend on the rods.

Now $\X_1F_0=0$, so $\X_0F_1=0$ and Lemma \ref{lem:invariant} applies to $F_1$. The equation of order $2$ is $\X_0F_2=a_2-\br{F_1}{\hH_3}_\circ$, because $\hH_2=K_\circ$ does not contain the particle. Since $a_2$ is holomorphic at $s_0$, the same argument shows that $F_1$ does not depend on the rods.

\emph{2. Round the time $s_1$ with $\hk=0$.} In $\X_0F_2=a_2$ and $\X_0F_3=a_3-\br{F_2}{\hH_3}_\circ-\br{F_0}{\hH_3}_*$ the right sides are holomorphic at $\hk=0$. So $F_2$ and $F_3$ are holomorphic at generic points of $\hk=0$. In the equation of order $4$,
\[
\X_0F_4=a_4-\X_1F_3-\X_2F_2-\X_3F_1-\X_4F_0 ,
\]
the only singular term at $\hk=0$ is $\br{F_0}{\hH_4}_*$, because the singular part of $\hH_4$ does not contain the rods. Hence its residue at $s_1$ is $0$. Write $F_0=\Phi(\kp,p,q)$. With $\hX_1=\hX(s_1)=-p\kp/q$ the condition is
\begin{equation}\label{eq:res2}
0=\Res_{s=s_1}\Bigl\{F_0,\frac{pq}{\hk^2\hX^2}\Bigr\}_*=\frac{12p^2}{q^2\hX_1^4}\Bigl(p\frac{\partial}{\partial p}-q\frac{\partial}{\partial q}-\kp\frac{\partial}{\partial\kp}\Bigr)\Phi .
\end{equation}
So $\Phi$ is a function of $pq$ and $p\kp=2i\ell_*$. By \eqref{eq:hom} it is homogeneous in $\ell_*$ of degree $-j_0$. This is the claimed form, and $\chi$ is rational because $F_0$ is rational in $q$.
\end{proof}

\subsection*{Three or more rods without a field}

\begin{proof}[Proof of the zero-field assertion of Theorem~\ref{m:plane}]
Let $n\ge3$, $g=0$, and for $N\ge2$ assume the assertion for $N$ rods. Let $F\in\cR$ be a first integral. By Lemma \ref{lem:key} with $a_i=0$ and by \eqref{eq:known}, $F-\chi(K)\ell^{-j_0}$ is a first integral in $\cR$ whose expansion begins at a higher order. Repeat this. The form $\dd F\wedge\dd K\wedge\dd\ell$ does not change, and its order in $\sigma$ exceeds every bound, so it is $0$.

Let $F$ be any meromorphic first integral. At zero momentum it has a leading form $F^\circ$ in the momenta, homogeneous of some degree $d$. It lies in $\cR$, and $\br{F^\circ}K=0$ because $K$ is homogeneous. So $F^\circ$ is a function of $K$ and $\ell$, that is $F^\circ=\ell^d\chi(K/\ell^2)$. Here $\chi$ is rational: since $n\ge3$, the space of momenta at a given position contains a line $\tau\mapsto\varpi_0+\tau\varpi_1$ with $\ell(\varpi_1)=0=K(\varpi_1)$ on which $K/\ell^2$ is a non-constant affine function of $\tau$. Hence $F-\ell^d\chi(K/\ell^2)$ is a meromorphic first integral of higher order at zero momentum. Repeating this, $\dd F\wedge\dd K\wedge\dd\ell$ vanishes to infinite order there, so it is $0$.
\end{proof}

\subsection*{An inhomogeneous equation}
The same reasoning also excludes a primitive of a particular position observable even though this observable is not invariant. In physical time we have the following assertion.

\begin{lemma}\label{lem:noR}
Let $n\ge3$. There is no $R\in\cR$ with $\br RK=\sum_jm_jx_j^-$.
\end{lemma}
\begin{proof}
Here $\sum_jm_jx_j^-=M\kappa+a_\circ-m\ve_-$ with $a_\circ=\sum_{j\le N}m_jx_j^-$ and $\ve_-=\sigma\varrho/\hX+O(\sigma^2)$. Suppose that $R$ exists and put $S=R-M\hk^2/(2\sigma^2q)$. Since $\X_0(\hk^2/2q)=\hk$, and since $\hk^2/2q$ commutes with $\hH_2$,
\[
\X S=\sigma^{-1}a_\circ-\frac{m\varrho}{\hX}+O(\sigma),
\]
where the terms of order $\sigma$ are holomorphic at $\hk=0$. If $S$ begins at an order $j_0\le-3$, Lemma \ref{lem:key} applies, and $S-\chi(K)\ell^{-j_0}$ satisfies the same equation and begins at a higher order. So we may assume $S=\sigma^{-2}S_{-2}+\sigma^{-1}S_{-1}+S_0+\cdots$. Then $\X_0S_{-2}=0$ and $\X_0S_{-1}=a_\circ-\br{S_{-2}}{\hH_3}_\circ$. As in part 1 of the proof of Lemma \ref{lem:key}, $S_{-2}$ does not depend on the rods, and $\X_0S_{-1}=a_\circ$. The expansion in the proof of Lemma \ref{lem:invariant} now gives
\[
S_{-1}=f_0+f_1\hX,\qquad \dot f_1=0,\qquad \dot f_0=a_\circ-pf_1 .
\]
The equation of order $0$ is $\X_0S_0=-m\varrho/\hX-\br{S_{-1}}{\hH_3}_\circ$. Its residue at $s_0$ is
\[
0=-\frac{m\varrho}p+\frac{m\varrho}2\Bigl(\frac1p\frac{\dd}{\dd s}\br{f_0}v_\circ+\br{f_1}v_\circ\Bigr).
\]
Since $f_1$ is a first integral of the rods, $\br{f_1}v_\circ$ is the derivative of $\br{f_1}{y^+}_\circ$. So the function $\br{f_0}v_\circ+p\br{f_1}{y^+}_\circ$ of the state of the $N$ rods has the constant derivative $2$. This contradicts Lemma \ref{lem:secular}.
\end{proof}

\section{A question}
\begin{question}
For spatial chains in a uniform field, do energy and the components of angular momentum fixing the field direction have full differential rank among all meromorphic first integrals?
\end{question}


\begin{thebibliography}{99}\small
\bibitem{Bu} A. A. Burov, On the non-existence of a supplementary integral in the problem of a heavy two-link plane pendulum, \emph{J. Appl. Math. Mech.} \textbf{50} (1986). \href{https://doi.org/10.1016/0021-8928(86)90070-5}{doi:10.1016/0021-8928(86)90070-5}.
\bibitem{Du} H. R. Dullin, Melnikov's method applied to the double pendulum, \emph{Z. Phys. B} \textbf{93} (1994), 521--528. \href{https://doi.org/10.1007/BF01314257}{doi:10.1007/BF01314257}.
\bibitem{Gh} \'E. Ghys, Sur les groupes engendr\'es par des diff\'eomorphismes proches de l'identit\'e, \emph{Bol. Soc. Brasil. Mat.} \textbf{24} (1993), 137--178. \href{https://doi.org/10.1007/BF01237675}{doi:10.1007/BF01237675}.
\bibitem{Le} E. E. Levi, Studii sui punti singolari essenziali delle funzioni analitiche di due o pi\`u variabili complesse, \emph{Ann. Mat. Pura Appl.} \textbf{17} (1910), 61--87.
\bibitem{Sa} V. Salnikov, Integrability of the double pendulum: the Ramis' question, \href{https://arxiv.org/abs/1303.4904}{arXiv:1303.4904}.
\bibitem{SS} T. Stachowiak and W. Szumi\'nski, Non-integrability of restricted double pendula, \href{https://arxiv.org/abs/1511.01850}{arXiv:1511.01850}.
\bibitem{Sz} W. Szumi\'nski and T. Kapitaniak, Dynamics and non-integrability of the variable-length double pendulum: exploring chaos and periodicity via the Lyapunov refined maps, \href{https://arxiv.org/abs/2602.21123}{arXiv:2602.21123}.
\bibitem{Zi} S. L. Ziglin, Branching of solutions and nonexistence of first integrals in Hamiltonian mechanics I, II, \emph{Funct. Anal. Appl.} \textbf{16} (1982), 181--189; \textbf{17} (1983), 6--17.

\bibitem{He} C. Hendrick, Chaos and analytic non-integrability of the classical double pendulum: a computer-assisted proof, preprint, 27 September 2026, \href{https://doi.org/10.5281/zenodo.23096228}{companion archive, v1.0.5}.
\end{thebibliography}
\end{document}